\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage[final]{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\newcommand{\HC}{\operatorname{HC}}
\newcommand{\dd}{\delta}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}

\newcommand{\rank}{\operatorname{rank}}
\newcommand{\stirling}[2]{\left\{\!\begin{matrix}#1\\#2\end{matrix}\!\right\}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\numberwithin{equation}{section}
\PaperTitle{Five-block facets of the hypergraph cut cone}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{5}
\PaperEditionDate{12 November 2026}
\hypersetup{pdftitle={Five-block facets of the hypergraph cut cone},pdfauthor={Robert Barritz}}

\begin{document}
\PaperTitleBlock
\begin{abstract}
The hypergraph cut cone consists of nonnegative combinations of crossing
indicators on a fixed visible vertex set. For a partition into five nonempty
blocks, we examine an eight-term inequality obtained from a five-vertex
separation. We prove that it defines a facet precisely when one distinguished
block is a singleton, and that the resulting family contains
$4n\stirling{n-1}{4}$ distinct facets. The proof identifies the kernel directions
needed when a vertex is duplicated and gives a valid decomposition when the
distinguished block is split. As a structural application, the six-vertex
dual is described using marked fractional edge covers. Vertices of the
resulting normalized section arise from base covers and marked sections of
one-dimensional faces. A hand derivation gives $7\,471$ facets in $33$
orbits under vertex relabeling. Lean verifies both totals by counting
minimal supports and their orbits, with one additional axis. An
exact-arithmetic census provides a separate cross-check.
\end{abstract}
\PaperAssuranceStatus{Machine-checked proofs establish the facet criterion
and count in Theorem~\ref{thm:fiveblock} and the two six-vertex totals in
Proposition~\ref{hc6:census}. The six-vertex proof was rebuilt from
source with Lean using pinned, checked external libraries. The
marked-cover classification and its individual class
counts remain provisional. They have a hand derivation, exact computational
comparisons and focused AI review, and still need full mechanical verification
or qualified human mathematical examination. No qualified human mathematical
examination of the paper is recorded. The attribution discussion now draws
on both published articles. Historical priority beyond that comparison
remains open.}

\section{Introduction}
An undirected hyperedge contributes one unit to a cut whenever it meets both
shores. A nonnegative weighted sum of these contributions is a symmetric
submodular function, but the converse fails. The resulting realization problem
asks which symmetric functions can be expressed in this restricted way.
It is important to fix the vertex set: allowing internal vertices and taking
minimum cuts gives a different model.

Let $V$ be a set of $n$ visible vertices. Write $\HC(V)$ for the cone generated
by the functions
\[
 \dd_E(X)=\one[E\cap X\ne\varnothing\ne E\setminus X],
 \qquad E\subseteq V,\quad |E|\ge2.
\]
Our ambient space consists of functions $f:2^V\to\R$ satisfying
$f(X)=f(V\setminus X)$ and $f(\varnothing)=0$.
For disjoint sets, juxtaposition denotes union: for example $AB=A\cup B$.
The central result concerns one specified family of inequalities, rather than
a complete facet description for arbitrary $n$.

\begin{theorem}\label{thm:fiveblock}
Let $V=A\sqcup B\sqcup C\sqcup D\sqcup E$ be a partition into five nonempty
blocks. The inequality
\begin{equation}\label{eq:fiveblock}
 L(f):=f(AB)+f(AC)+f(AD)+f(AE)
       -f(A)-f(CD)-f(CE)-f(DE)\ge0
\end{equation}
is valid on $\HC(V)$. It defines a facet if and only if $|B|=1$.
For $n\ge5$, this family contains $4n\stirling{n-1}{4}$ distinct facets,
where $\stirling{m}{4}$ denotes a Stirling number of the second kind.
\end{theorem}

Validity follows by contracting each block to a point. Facetness is the
obstacle: a surjective map between cones need not pull a facet back to a
facet. Here four blocks may be expanded arbitrarily, whereas expanding $B$
destroys extremality. The proof explains this asymmetry. On the kernel of a
single-vertex contraction, tight generators become Boolean monomials and
their complements. Their span supplies exactly the extra directions required
for a facet. When $B$ has two vertices, a signed perturbation instead gives
two nonproportional valid functionals whose sum is $2L$.

\paragraph{Prior work and attribution.}
Fujishige and Patkar~\cite{FP2001} study realization as graph and directed
hypernetwork cut functions. The directed hypernetwork characterization in
that paper is not a characterization of the present undirected cone.
Grishuhin~\cite[Theorem~4.1, p.~28]{G1989} proves that the cuts of
nonempty even subsets form a basis of the symmetric normalized space.
For a fixed even size $r$, Grishuhin~\cite[Theorem~4.5, p.~30]{G1989}
describes the facets of the cone generated by the cuts $\dd_F$ with
$|F|=r$, relative to its linear span. The cone $\HC(V)$ allows edges
of different sizes in the same realization.

Yamaguchi~\cite[Theorem~2.7, p.~2010]{Y2016} explicitly credits Grishuhin
for the basis, restates it as the even standard form
\cite[Theorem~3.5, p.~2011]{Y2016}, and gives the signed replacement
identities used below \cite[Corollary~4.4, p.~2014]{Y2016}. Yamaguchi
presents his necessary conditions for nonnegative realization
\cite[Theorem~3.3, p.~2010]{Y2016} as an extension of Grishuhin's
fixed-size result. Remark~2 on the same page shows their insufficiency.
The coefficient bounds in that remark, also given in the technical report
\cite[Remark~2, p.~5]{Y2014}, imply the five-vertex separation underlying
\eqref{eq:fiveblock}, namely $2a_{ab}+b_a\ge0$ in the even-basis coordinates of~\eqref{eq:even5coords}, up to relabeling.
The complete five-vertex description is a short consequence of the
replacement identities, and the six-vertex balance equations
\eqref{hc6:balance} use the same five-edge identity.

Our comparison of the two published articles identified the antecedents
above. We found no statement in either article of the all-$n$ facet
criterion and count or of the six-vertex marked-cover classification
and counts. Historical priority beyond these two sources remains open.

Version~2 reported the six-vertex totals with exact computational evidence.
Version~3 derived them from the cover geometry. Version~4 added Lean
proofs of both totals through a separate count of minimal supports.

The six-vertex application separates a long finite list into understandable
geometric classes. After a linear change of dual coordinates, normalize
$\sum x_e=1$ and write $h=u+x$ for the sum of the two edge-weight vectors.
Write $\deg_h(v)=\sum_{e\ni v}h_e$. The relevant polyhedron becomes
\[
 \{(h,x):h\ge0,\ \deg_h(v)\ge1,\ 0\le x\le h,\ \sum_e x_e=1\}.
\]
Its vertices have at most one coordinate strictly between $0$ and $h_e$.
Vertices over base covers come from vertices of their marking fibers.
Every other vertex has no partial edge and arises from a proper hyperplane
cut through the relative interior of a one-dimensional face of the
fractional edge-cover polyhedron. The generic face arguments
are elementary; their role is to explain this particular cut cone.

The paper first recalls the required basis identities. It then proves
Theorem~\ref{thm:fiveblock} and its counting assertion. The final mathematical
section develops the six-vertex application and derives the finite
classification, with representative marked covers. The supporting archive
provides the Lean proofs of Theorem~\ref{thm:fiveblock} and the two
six-vertex totals, along with the separate computational cross-check.

\section{Even coordinates and the five-vertex starting point}\label{sec:basis}
Let $\mathcal S(V)$ denote the symmetric normalized function space above.
It has dimension $d_n=2^{n-1}-1$, since one may choose one coordinate for
each complementary pair of nontrivial shores.
For nonempty $I\subseteq V$, define the M\"obius coefficient
\[
 M_I(f)=\sum_{J\subseteq I}(-1)^{|I|-|J|}f(J).
\]
The basis is due to Grishuhin \cite[Theorem~4.1, p.~28]{G1989}.
The replacement identities are the triple and five-edge cases of
Yamaguchi's formula \cite[Corollary~4.4, p.~2014]{Y2016}.

\begin{lemma}\label{lem:evenbasis}
The functions $\dd_F$ with $F$ nonempty and even form a basis of
$\mathcal S(V)$. For a triple $T$ and a five-set $W$,
\begin{align}
 \dd_T&=\tfrac12\sum_{e\in\binom T2}\dd_e,\label{eq:triple}\\
 \dd_W&=\tfrac12\sum_{F\in\binom W4}\dd_F
               -\tfrac14\sum_{e\in\binom W2}\dd_e.\label{eq:fiveidentity}
\end{align}
\end{lemma}
\begin{proof}
In Boolean variables recording membership in a shore,
$\dd_E=1-\prod_{i\in E}x_i-\prod_{i\in E}(1-x_i)$. Hence
\[
 M_I(\dd_E)=-\one[I=E]-(-1)^{|I|}\one[I\subseteq E].
\]
Restricting $I,E$ to nonempty even sets, and ordering them by decreasing
cardinality, gives a triangular evaluation matrix with diagonal $-2$.
There are $d_n$ such sets, proving the basis assertion.
For~\eqref{eq:triple}, a nontrivial cut of a triple crosses two of its pairs.
For~\eqref{eq:fiveidentity}, a cut of $W$ with shore size one crosses four
four-sets and four pairs; a cut with shore size two crosses five four-sets
and six pairs. The stated combination has value one in both cases.
Complement symmetry and the trivial shores cover all possibilities.
\end{proof}

In particular, $\HC(V)$ is full-dimensional in $\mathcal S(V)$ and pointed,
since its generators are coordinatewise nonnegative in cut-value
coordinates $f(X)$. A nonzero valid
functional defines a facet precisely when its tight generators span a
subspace of dimension $d_n-1$.

For $|V|=5$, write the unique even-basis representation as
\begin{equation}\label{eq:even5coords}
 f=\sum_{e\in\binom V2}a_e\dd_e+
     \sum_{i\in V}b_i\dd_{V\setminus\{i\}}.
\end{equation}
The numbers $a_e,b_i$ can be signed. If $f$ has a nonnegative realization
$c$, the identities in Lemma~\ref{lem:evenbasis} give
\[
 a_{uv}=c(uv)+\tfrac12\sum_{w\notin\{u,v\}}c(uvw)-\tfrac14c(V),
 \qquad b_i=c(V\setminus\{i\})+\tfrac12c(V).
\]
These are the equations used in \cite[Remark~2, p.~2010]{Y2016}
and in the technical report \cite[Remark~2, p.~5]{Y2014}.
Consequently $2a_{uv}+b_i\ge0$ for every $uv,i$.
More generally, replace triples positively by pairs and let $\tau=c(V)$.
A nonnegative realization exists exactly when
\[
 \max\bigl(0,\max_e(-4a_e)\bigr)\le\min_i(2b_i).
\]
Indeed one may choose capacities $c(e)=a_e+\tau/4$ and
$c(V\setminus\{i\})=b_i-\tau/2$. Eliminating $\tau$ yields
\begin{equation}\label{eq:hc5description}
 b_i\ge0\quad(i\in V),\qquad
 2a_e+b_i\ge0\quad(e\in\tbinom V2,\ i\in V).
\end{equation}
Thus the 55-condition description is an elementary projection of known
identities, not a new separation mechanism. For singleton labels
$a,b,c,d,e$, evaluation on the even basis gives $L(f)=2a_{ab}+b_a$.
Taking $u=b$ and $v=a$ in Yamaguchi's Remark~2 identifies its pair $uv$
and four-edge $V\setminus\{v\}$ with these two coefficient indices.
The facet proof below begins with that particular inequality.

\section{The five-block facet criterion}\label{sec:fiveblock}

The proof of Theorem~\ref{thm:fiveblock} separates two issues. Contracting
blocks proves validity immediately. Facetness requires the tight generators
to span all but one ambient direction. We first express the additional
directions created by a vertex duplication as Boolean functions. The crucial
distinction is then visible: duplicating a vertex in $A,C,D,E$ supplies every
required direction, whereas splitting $B$ gives an explicit decomposition
of the inequality.

\subsection{A criterion for duplicating one vertex}

Let $a\in V$, let $v\notin V$, and put $W=V\cup\{v\}$. The map
$q:W\to V$ fixes $V$ and sends $v$ to $a$. For a symmetric normalized
function on $W$ define
\[
 (P f)(S)=f\bigl(q^{-1}(S)\bigr),\qquad S\subseteq V.
\]
Then $P\dd_F=\dd_{q(F)}$, where a singleton image means the zero
function. In particular, $P$ maps $\HC(W)$ onto $\HC(V)$: to obtain any
old generator, choose its vertices in $V$. Thus a valid functional
$\lambda$ pulls back to the valid functional $\lambda P$.

Write $R=V\setminus\{a\}$. For $M\subseteq R$ and $U\subseteq R$, let
\[
 m_M(U)=\mathbf 1[M\subseteq U],\qquad
 m_M^c(U)=m_M(R\setminus U).
\]
The superscript $c$ complements the argument; it does not complement the
index $M$. The functions $m_M$, including $m_\varnothing=1$, are the
ordinary multilinear monomials on the Boolean cube and form a basis of
its real function space.

\begin{lemma}[Duplication criterion]\label{lem:duplication}
Suppose that $\lambda$ is valid on $\HC(V)$ and defines a facet, and put
\[
 \mathcal T_a=
 \{M\subseteq R:M\ne\varnothing,\ \lambda(\dd_{M\cup\{a\}})=0\}.
\]
The pullback $\lambda P$ defines a facet of $\HC(W)$ if and only if
\begin{equation}\label{eq:duplication-span}
 \operatorname{span}\bigl(\{1\}\cup
        \{m_M,m_M^c:M\in\mathcal T_a\}\bigr)
       =\R^{2^R}.
\end{equation}
Here $\R^{2^R}$ denotes the space of real functions on the subsets of $R$.
\end{lemma}

\begin{proof}
Embed an old symmetric function $g$ in the new space by
$(Jg)(X)=g(X\cap V)$. Then $PJ$ is the identity. The old tight
generators therefore supply $d_n-1$ independent directions in the new
tight span, where $d_n=2^{n-1}-1$ and $n=|V|$.

Consider what can be added over an old tight generator. If its support
does not contain $a$, there is no new choice. A support $M\cup\{a\}$,
with $M\ne\varnothing$, has precisely the three preimages
\[
 M\cup\{a\},\qquad M\cup\{v\},\qquad M\cup\{a,v\}.
\]
Their differences from the first preimage lie in $\ker P$. The only
nonzero generator with singleton contraction image is $\dd_{\{a,v\}}$.
Let $\mathcal L_V$ and $\mathcal L_W$ be the spans of the old and new
tight generators. Let $\mathcal D$ be the span of $\dd_{\{a,v\}}$ and
\[
 \dd_{M\cup\{v\}}-\dd_{M\cup\{a\}},\qquad
 \dd_{M\cup\{a,v\}}-\dd_{M\cup\{a\}},
 \qquad M\in\mathcal T_a.
\]
Each new tight generator is either a $J$-image of an old tight generator,
such a $J$-image plus one of these differences, or $\dd_{\{a,v\}}$.
The differences and $\dd_{\{a,v\}}$ themselves lie in the new tight span.
Hence $\mathcal L_W=J(\mathcal L_V)+\mathcal D$, with
$\mathcal D\subseteq\ker P$. Since $PJ=\mathrm{id}$,
$J(\mathcal L_V)\cap\ker P=\{0\}$, and consequently
$\mathcal L_W\cap\ker P=\mathcal D$. In particular,
$\dim\mathcal L_W=\dim\mathcal L_V+\dim\mathcal D$.

A function in $\ker P$ vanishes on cuts that keep $a,v$ together.
By symmetry it is uniquely specified by its values on the separating
cuts $\{a\}\cup U$, $U\subseteq R$, with $v$ outside. Thus
$\ker P\cong\R^{2^R}$. On these cuts the displayed directions have
values, respectively,
\[
 1,\qquad m_M-m_M^c,\qquad m_M.
\]
For example, $\dd_{M\cup\{a\}}=1-m_M$ on such a cut, whereas
$\dd_{M\cup\{a,v\}}=1$. Their difference is $m_M$.
It follows that the new tight rank is exactly $d_n-1$ plus the
dimension of the span in~\eqref{eq:duplication-span}.
Since $d_{n+1}-d_n=2^{n-1}=2^{|R|}$, that rank is $d_{n+1}-1$
exactly under the stated condition. The constant comes from
$\dd_{\{a,v\}}$ separately; an empty index need not belong to
$\mathcal T_a$.
\end{proof}

\subsection{The five-vertex starting point and validity}

On $V=\{a,b,c,d,e\}$, evaluate the functional of
Theorem~\ref{thm:fiveblock} on the cut generators. Its only positive
values are
\begin{equation}\label{eq:fiveblock-positive}
\begin{array}{c|c}
 \text{hyperedge}&L(\dd_F)\\ \hline
 \{a,b\}&2\\
 \{a,b,t\},\quad t\in\{c,d,e\}&1\\
 \{b,c,d,e\}&1.
\end{array}
\end{equation}
All other generators have value zero. This calculation can be made by
whether $F$ contains $a,b$ and how many of $c,d,e$ it contains; it proves
validity. As explained in the introduction, this base separating
inequality is already implicit in Yamaguchi's counterexample argument
\cite[Remark~2, p.~2010]{Y2016}, also given in the technical
report \cite[Remark~2, p.~5]{Y2014}. It supplies the starting point
for the facet argument.

There are fifteen even hyperedges on five vertices, and their cut
functions form a basis of the fifteen-dimensional symmetric normalized
space. Thirteen are tight: all except $\{a,b\}$ and $\{b,c,d,e\}$.
The full five-edge is also tight, and the known replacement identity is
\begin{equation}\label{eq:full-five-replacement}
 \dd_V=\frac12\sum_{|F|=4}\dd_F
            -\frac14\sum_{|F|=2}\dd_F.
\end{equation}
It follows either from the even-basis calculus or by checking cuts of
sizes one and two, which represent every nontrivial cut up to complement.
Its two coordinates at the omitted even edges are nonzero. Thus
$\dd_V$ is independent of the thirteen tight even generators. The tight
rank is fourteen, so the inequality defines a facet of $\HC(V)$.

For a partition into arbitrary nonempty blocks $A,B,C,D,E$, contract each
block to its label. The image of every cut generator is its block-support
generator, or zero if the support meets only one block. Therefore the
five-block inequality is valid for every such partition.

\subsection{Facetness when the helper block is a singleton}

Assume $B=\{b\}$. Starting with five singleton blocks, every desired
partition can be built by duplicating vertices inside $A,C,D,E$.
We show that each of these duplications preserves facetness.

Suppose that $x$ is the vertex being duplicated, and put
$R=V\setminus\{x\}$ and $U=R\setminus\{b\}$.
Every positive generator in~\eqref{eq:fiveblock-positive}, and hence every
positive generator after block contraction, contains $b$. For every nonempty
$M\subseteq U$, the edge $\{x\}\cup M$ is therefore tight, and
Lemma~\ref{lem:duplication} supplies both $m_M$ and $m_M^c$ on $2^R$.
In particular, its span contains every monomial avoiding $b$, with the empty
monomial supplied by the separate constant.

Quotient by this subspace. Explicitly, the quotient is represented by the map
\[
 (\Delta_b g)(Z)=g(Z\cup\{b\})-g(Z),\qquad Z\subseteq U,
\]
whose kernel is exactly the functions independent of the Boolean variable
$z_b$. Representatives for the remaining monomials are $z_bm_M$,
$M\subseteq U$. Complementary monomials in the following quotient argument
are taken on $2^U$. A tight incident edge $\{x,b\}\cup M$ supplies
\[
 z_bm_M\quad\text{and}\quad -z_bm_M^c,
\]
because $(1-z_b)m_M^c\equiv-z_bm_M^c$ modulo the monomials avoiding $b$.
It is therefore enough to show that the ordinary and complementary monomials
indexed by these tight $M$ span all functions on $2^U$.

\paragraph{Duplicating a vertex of $A$.}
An edge $\{x,b\}\cup M$ is tight exactly when $M$ meets at least two
of $C,D,E$. Choose $c\in C$, $d\in D$, $e\in E$. On the three
Boolean variables $z_c,z_d,z_e$, the available ordinary monomials include
$z_cz_d,z_cz_e,z_dz_e,z_cz_dz_e$, as do their complementary monomials.
The identities
\begin{align*}
 (1-z_c)(1-z_d)-z_cz_d&=1-z_c-z_d,\\
 (1-z_c)(1-z_e)-z_cz_e&=1-z_c-z_e,\\
 (1-z_d)(1-z_e)-z_dz_e&=1-z_d-z_e,\\
 (1-z_c)(1-z_d)(1-z_e)+z_cz_dz_e-z_cz_d-z_cz_e-z_dz_e
   &=1-z_c-z_d-z_e
\end{align*}
show that their span also contains $1,z_c,z_d,z_e$: subtract the last
right-hand side from the first three to recover $z_e,z_d,z_c$, and then
recover $1$. Hence the span is the full eight-dimensional function
space on these variables.

Adding any subset of $U\setminus\{c,d,e\}$ to one of the four
displayed supports keeps the edge tight. On these remaining variables,
the ordinary monomials form a basis, as do the complementary monomials.
For each displayed ordinary or complementary factor, we consequently
obtain its product with every function on the remaining cube. The full
three-variable span therefore tensors with the full remaining function
space. Lemma~\ref{lem:duplication} proves facetness after the duplication.

\paragraph{Duplicating a vertex of $C$.}
The other two cases follow by permuting $C,D,E$. Membership of $M$ in
$C\setminus\{x\}$ has no effect on tightness, so those variables are
free tensor factors. On $A\cup D\cup E$, the only nontight support
patterns are
\[
 \begin{array}{c|ccc}
       &M\cap A&M\cap D&M\cap E\\ \hline
       &\ne\varnothing&\varnothing&\varnothing\\
       &\varnothing&\ne\varnothing&\ne\varnothing.
 \end{array}
\]
Thus ordinary tight monomials give every monomial except those supported
on a nonempty subset of $A$, and those meeting both $D,E$ while avoiding
$A$. The constant is available, since the edge $\{x,b\}$ is tight.

First fix $d\in D$. For every nonempty $I\subseteq A$, the support
$I\cup\{d\}$ is tight, so we have
\[
 m_{I\cup\{d\}}^c
      =\prod_{i\in I}(1-z_i)(1-z_d).
\]
In its monomial expansion, every term involving $d$ is tight. The
remaining terms are indexed by subsets of $I$. Induction on $|I|$
therefore recovers $m_I$, whose coefficient is $(-1)^{|I|}\ne0$.

Next fix $a\in A$. For nonempty $J\subseteq D$ and $K\subseteq E$,
the support $\{a\}\cup J\cup K$ is tight. Expand its complementary
monomial. Terms containing $a$ are tight or are among the pure-$A$
monomials just recovered. Terms avoiding $a$ but missing $D$ or $E$
are tight. Of the remaining terms, the one indexed by $J\cup K$ has
coefficient $(-1)^{|J|+|K|}$; all others have smaller support.
Induction on $|J|+|K|$ recovers every missing monomial.

We have obtained the full function space on $A\cup D\cup E$.
For each tight support, arbitrary subsets of $C\setminus\{x\}$
may be included without changing tightness. As in the preceding case,
the ordinary and complementary bases on these free variables supply
the full tensor factor. This completes the duplication criterion.

Every step building the four expandable blocks preserves facetness.
Together with the five-vertex starting point, this proves the sufficiency
part of Theorem~\ref{thm:fiveblock} for all $n$.

\subsection{Why splitting the helper block destroys facetness}

First use six singleton labels $a,b,v,c,d,e$, with helper block
$B=\{b,v\}$. Let $L$ be the corresponding pullback and put
\begin{equation}\label{eq:helper-decomposition}
 H(f)=f(av)-f(ab)+
      \sum_{t\in\{c,d,e\}}\bigl(f(abt)-f(avt)\bigr).
\end{equation}
We claim that both $L+H$ and $L-H$ are valid.
For an edge containing both or neither of $b,v$, its support is fixed
by swapping $b,v$, whereas $H$ changes sign. Hence its $H$-value is zero.
For an edge containing $b$ but not $v$, write it as $\{b\}\cup F$.
The only nonzero cases are
\[
\begin{array}{c|cc}
 F&L&H\\ \hline
 \{a\}&2&-2\\
 \{a,t\},\quad t\in\{c,d,e\}&1&-1\\
 \{c,d,e\}&1&-1.
\end{array}
\]
In all other admissible cases both values vanish. Swapping $b,v$ gives
$H=L$ for edges containing $v$ but not $b$. This exhausts the generator
cases and proves the claim, using $L\geq0$ in the first case.

On $\dd_{\{a,b\}}$, the two valid functionals have values $0,4$;
on $\dd_{\{a,v\}}$, they have values $4,0$. They are nonzero and
nonproportional. Thus
\[
 L=\tfrac12(L+H)+\tfrac12(L-H)
\]
is a nontrivial decomposition in the dual cone. Since a facet functional
of a full-dimensional cone spans an extreme dual ray, $L$ is not a facet
functional.

For an arbitrary helper block with at least two vertices, partition it
into two nonempty subblocks and contract them, together with $A,C,D,E$,
to these six labels. This contraction maps the larger cone onto the
six-vertex cone and is surjective on their ambient spans. Pulling back
the two valid functionals in the decomposition preserves their
nonproportionality. Hence the larger five-block inequality is also
nonfacet. This proves necessity.

\subsection{Recovering the indexing partition and counting facets}

Choose $b$ in $n$ ways, partition the remaining vertices into four
nonempty unordered blocks, and choose one of the four as $A$.
The expression is symmetric in the remaining three blocks $C,D,E$.
This yields $4n\stirling{n-1}{4}$ possible indices. We must still
exclude coincidences between their facet rays.

The set of positive generator supports determines the index. Every
positive support contains $b$. If $|A|\geq2$, the positive pairs
$\{b,a\}$, $a\in A$, have intersection exactly $\{b\}$.
If $A=\{a\}$, intersect the positive pair $\{a,b\}$ with a
positive four-edge $\{b,c,d,e\}$, choosing one vertex from each of
$C,D,E$. Again the intersection is $\{b\}$. Thus $b$ is the unique vertex
common to all positive generator supports. The positive pairs then recover
$A$.

Now restrict attention to four-edges that contain $b$ and avoid $A$.
Among this restricted class, the positive edges are exactly
$\{b,c,d,e\}$ with one vertex from each of $C,D,E$. Two vertices
outside $A\cup\{b\}$ lie in the same block precisely when no such
positive four-edge contains both. If they lie in different blocks,
nonemptiness of the third block supplies the needed witness.
Thus the unordered triple $\{C,D,E\}$ is recovered as well.

Positive rescaling of a functional does not change which generators
have positive value. The reconstruction therefore proves that distinct
indices give distinct facet rays, establishing the stated exact count.
For example, at $n=6$, the case $|A|=2$ gives $6\binom52=60$
facets; the case with a two-vertex block among $C,D,E$ gives
$6\cdot5\binom42=180$. Their sum is $240$.

\section{Six vertices and marked fractional edge covers}
\label{sec:hc6}

The all-$n$ theorem concerns one family of supporting inequalities.  On six
vertices a different viewpoint organizes the entire dual cone. After setting
aside the $z$-axis and the fifteen pure-$u$ rays, the remaining extreme rays
correspond to marked fractional edge covers of $K_6$.  The reduction below uses
the credited even-hyperedge basis and elementary face geometry.  It explains
the finite classification without presenting its previously supplied numerical
total as a new discovery.

A valid nonzero functional defines a facet exactly when it generates
an extreme dual ray. By Lemma~\ref{lem:evenbasis}, the cone has full span.
If the tight generators span a hyperplane, every valid summand vanishes
on that span and is a nonnegative multiple of the functional. In higher
codimension, perturb in a nonproportional direction annihilating that
span. Small perturbations in both directions preserve validity because
the finitely many other generator evaluations are positive.

\subsection{From cut values to graph balances}

Fix $V=\{0,1,\ldots,5\}$ and write $\mathcal E=\binom{V}{2}$.  For a linear
functional $\lambda$ on the space of symmetric normalized functions, put
\begin{equation}\label{hc6:coordinates}
 x_e=\lambda(\dd_e),\qquad
 u_e=2\lambda(\dd_{V\setminus e}),\qquad
 z=\lambda(\dd_V),\qquad
 s_v=4\lambda(\dd_{V\setminus\{v\}}).
\end{equation}
The $15+15+1$ coordinates $x,u,z$ specify $\lambda$ uniquely by the even
basis.  The coordinate map commutes with permutations of $V$.
The $s_v$ are determined coordinates, introduced to record the
remaining validity conditions. The pair, four-edge and full-edge
generators require $x,u,z\geq0$. By Lemma~\ref{lem:evenbasis}, triples
add no constraint.
For $W=V\setminus\{v\}$, apply the five-edge identity~\eqref{eq:fiveidentity}.
Each four-set $F\subseteq W$ contributes $u_{V\setminus F}$, indexed by
a pair containing $v$. Each pair $e\subseteq W$ contributes $-x_e$,
indexed by a pair avoiding $v$. Hence
\begin{equation}\label{hc6:balance}
 s_v=\sum_{e\ni v}u_e-\sum_{e\not\ni v}x_e\geq0.
\end{equation}
These conditions exhaust hyperedge sizes $2$ through $6$.  Consequently
\begin{equation}\label{hc6:product}
 \HC(V)^*\simeq K\times\R_{\geq0},\qquad
 K=\left\{(u,x,s)\geq0:
       \sum_{e\ni v}u_e-\sum_{e\not\ni v}x_e-s_v=0\ (v\in V)\right\},
\end{equation}
where the last factor is $z$.  A ray with both factors nonzero splits into
two nonproportional nonnegative summands, so the product contributes precisely
the rays of $K$ and one additional $z$-axis ray.

Set $t=\sum_e x_e$.  The face $t=0$ has $x=0$ and
$s_v=\sum_{e\ni v}u_e$; it has $15$ rays, one for each pair.  For $t>0$,
normalize to $t=1$ and put $h=u+x$.  Equation \eqref{hc6:balance} becomes
$\deg_h(v)=1+s_v$.  Thus the section of $K$ at $t=1$ is affinely isomorphic to
\begin{equation}\label{hc6:PQ}
 \begin{split}
 P&=\{h\in\R_{\geq0}^{\mathcal E}:\deg_h(v)\geq1\ (v\in V)\},\\
 Q&=\{(h,x):h\in P,\ 0\leq x_e\leq h_e\ (e\in\mathcal E),\ \sum_e x_e=1\}.
 \end{split}
\end{equation}
The inverse is $u=h-x$ and $s_v=\deg_h(v)-1$.

A positive-$t$ ray of $K$ is extreme if and only if its normalized point is
a vertex of $Q$.  The possible $t=0$ directions cannot simply be discarded:
if a normalized vector splits as $w=a+b$ with $t(a)=0$, then
$w\pm\varepsilon a=(1\pm\varepsilon)a+b$ both lie in the section for
$0<\varepsilon<1$.  If both summands have positive $t$, their normalizations
instead give a nontrivial convex decomposition.  Conversely a section segment
gives a nontrivial cone decomposition.  This proves the claimed correspondence
even though $Q$ is unbounded.

\subsection{The marking theorem}

Call $e$ \emph{partial} at $(h,x)$ when $0<x_e<h_e$.  A nonpartial marking
selects some full positive edge weights and leaves the others unmarked.
For an edge set $S$, write $h(S)=\sum_{e\in S} h_e$.

\begin{proposition}[Vertices of the marked section]\label{hc6:marking}
Every vertex of $Q$ has at most one partial edge.  If exactly one edge is
partial, then $h$ is a vertex of $P$.  If $h$ is a vertex of $P$, a point
$(h,x)$ is a vertex of $Q$ precisely when $x$ is a vertex of its fiber
$\{0\leq x\leq h:\sum_e x_e=1\}$.

If there is no partial edge and $S=\{e:x_e=h_e>0\}$, then $(h,x)$ is a
vertex of $Q$ precisely when $h$ is a vertex of
$P\cap\{h(S)=1\}$.  If such $h$ is not a vertex of $P$, it lies in the
relative interior of a one-dimensional face of $P$, cut properly by that
hyperplane. Conversely, every proper cut of the relative interior of a
one-dimensional face $F$ of $P$ by $h(S)=1$ gives a vertex of the section,
and hence a vertex of $Q$ with $x_e=h_e$ on $S$ and $x_e=0$ elsewhere.
The face may be bounded or unbounded.
\end{proposition}

\begin{proof}
Two partial coordinates allow opposite sufficiently small changes of $x$
with $h$ fixed, preserving the sum.  Conversely, with at most one partial
coordinate, the active bounds fix every other coordinate and the sum fixes
the remaining one.  This characterizes the fiber vertices.

Suppose $k$ is partial and $h$ is not a $P$ vertex.  A nonzero two-sided
feasible direction $d$ at $h$ keeps all zero coordinates zero.  On full
marked coordinates set $x_e=h_e$, and on the other nonpartial coordinates
set $x_e=0$; set
$x_k=1-\sum_{e\in S}h_e$.  Along $h\pm\varepsilon d$ the strict bounds at
$k$ persist for sufficiently small $\varepsilon>0$.  This yields a section
segment through $(h,x)$, a contradiction.  If $h$ is a $P$ vertex, any convex
decomposition in $Q$ first fixes $h$, and then is a decomposition in its
fiber, proving the stated converse.

With no partial edge, the active equalities $x_e=0$ or $x_e=h_e$ hold in
both terms of every convex decomposition.  Such decompositions therefore
correspond exactly to those of $h$ in $P\cap\{h(S)=1\}$.  A zero $h_e$ can
be assigned either marking without changing the point.  Finally, let $F$
be the minimal $P$ face containing a new section vertex $h$.  Since $h$ is
in $\operatorname{relint}F$, a hyperplane through it either contains $F$ or
cuts its relative dimension by one.  A section vertex that is not a $P$
vertex must therefore have $\dim F=1$ and be a proper cut of $F$.
Conversely, if the hyperplane cuts a one-dimensional $P$ face $F$ properly
at $h$, then $F\cap\{h(S)=1\}=\{h\}$ is a face of the section
$P\cap\{h(S)=1\}$. Thus $h$ is a section vertex, and the preceding
no-partial equivalence gives the asserted $Q$ vertex.
\end{proof}

\subsection{Base covers and their markings}

We recall the needed edge-cover geometry with a proof, to keep the
application independent of an unverified source attribution for these standard
incidence facts.

\begin{lemma}\label{hc6:base-covers}
A point $h\in P$ is a vertex if and only if its positive support is a
disjoint union of stars with all weights $1$ and odd cycles with all weights
$1/2$, covering every vertex.  Single edges count as stars.
\end{lemma}

\begin{proof}
After its zero coordinates are fixed, $h$ is a vertex precisely when the
incidence columns of its support restricted to tight degree rows are
independent.  In a connected support component with $v$ vertices, $m$ edges
and $\ell$ loose degree rows, this gives $m\leq v-\ell$; connectivity gives
$m\geq v-1$.  Thus $\ell\leq1$.

If $\ell=1$, the component is a tree.  A loose leaf would have an incident
edge of weight greater than $1$, making its neighbour loose too; hence every
leaf is tight.  Its incident edge has weight $1$, so a neighbour with another
positive incident edge cannot be tight.  Every leaf is consequently adjacent
to the unique loose vertex.  A tree with this property is a star: otherwise
a vertex farthest from the loose vertex would be a leaf at distance at least
two.  All star weights are $1$.

If $\ell=0$, a tree can only be a single edge by the same tight-leaf argument.
Otherwise $m=v$, so the component is unicyclic.  Any tree attachment would
again create a tight leaf with a neighbour incident to another positive
edge, which is impossible.  The component is therefore a cycle.  An even
cycle has the alternating nonzero kernel vector for its incidence columns,
so independence requires an odd cycle.  Its degree equations give all
weights $1/2$.  Conversely a unit star has independent columns on its leaf
rows, and an odd cycle has independent full incidence columns.  Disjoint
components preserve independence, proving sufficiency.
\end{proof}

On six vertices an odd-cycle component must be a triangle, since a five-cycle
would leave one uncovered vertex.  All $P$ vertices are consequently listed
in Table~\ref{hc6:base-table}.  The counts follow by choosing the component
vertex sets and star centres: for example the two three-vertex components
have $\frac12\binom63=10$ unordered partitions and $3^2$ centre choices.

\begin{table}[ht]
\centering
\begin{tabular}{lrr}
Support components & Covers & Positive edges\\\hline
$K_{1,5}$ & $6$ & $5$\\
$K_{1,3}$ and $K_2$ & $\binom64\,4=60$ & $4$\\
Two $K_{1,2}$ & $\frac12\binom63\,3^2=90$ & $4$\\
Three $K_2$ & $15$ & $3$\\
Half triangle and $K_{1,2}$ & $\binom63\,3=60$ & $5$\\
Two half triangles & $\frac12\binom63=10$ & $6$\\\hline
Total & $241$ &
\end{tabular}
\caption{Vertices of the six-vertex fractional edge-cover polyhedron.}
\label{hc6:base-table}
\end{table}

For a nonpartial marking over a $P$ vertex, the selected full weights must
sum to $1$.  The all-unit types give
$6\cdot5+60\cdot4+90\cdot4+15\cdot3=675$ possibilities.  A triangle-star
cover permits either one of its two unit edges or two of its three half
edges, giving $60(2+3)=300$.  Two half triangles give
$10\binom62=150$.  Thus there are $1125$ such vertices.

A genuinely partial edge must instead be a unit edge of a triangle-star
cover: mark one full half edge and half of one unit edge.  This gives
$60\cdot3\cdot2=360$.  To see that no case is missing, a partial half edge
would require the full marked weights to sum strictly between $1/2$ and $1$,
impossible when they are multiples of $1/2$.  For all-unit covers, the
remaining weight after full marks is an integer, so cannot be strictly
between $0$ and $1$.

For example, put $h_{01}=h_{02}=h_{12}=1/2$ and $h_{34}=h_{35}=1$, and
mark $x_{01}=x_{34}=1/2$.  The only partial edge is $34$.  This is a base
cover vertex and a fiber vertex, so Proposition~\ref{hc6:marking} proves its
extremality.  Its primitive graph coordinates are
\begin{equation}\label{hc6:partial-example}
 u_{02}=u_{12}=u_{34}=1,\quad u_{35}=2,\quad
 x_{01}=x_{34}=1,\quad s_3=2,
\end{equation}
with omitted coordinates and $z$ zero; their sum $t=2$ explains the scaling.

New section vertices can have different fractions.  Consider
\begin{equation}\label{hc6:bounded-example}
 \begin{gathered}
 h_{01}=h_{34}=1-q,\qquad
 h_{02}=h_{12}=h_{35}=h_{45}=q,\\
 h_{25}=1-2q,\qquad 0\leq q\leq\tfrac12,
 \end{gathered}
\end{equation}
with all other coordinates zero.  All six degrees equal $1$.  The degree
equations on the displayed support have this one-parameter solution, so
\eqref{hc6:bounded-example} is a bounded one-dimensional face of $P$.
Marking $S=\{02,12,35,45\}$ gives $h(S)=4q=1$, hence $q=1/4$ and a $Q$
vertex.  Its primitive graph ray has
$x_{02}=x_{12}=x_{35}=x_{45}=1$, $u_{01}=u_{34}=3$, $u_{25}=2$, and $s=0$.
These fractions concern the normalization $\sum x=1$.  Recovering a
functional in cut coordinates uses the inverse of
\eqref{hc6:coordinates} and may require another rescaling; no identification
of the two denominator patterns follows from base-cover half-integrality.

\subsection{Unbounded sections: a short count}
\label{hc6:unbounded}

The unbounded one-dimensional faces also admit a small direct classification.
The recession cone of $P$ is the nonnegative orthant.  For a face, its
recession directions additionally satisfy zero-coordinate constraints and
some tight degree equalities.  Those equalities have nonnegative incidence
coefficients, so its recession cone is a coordinate face of the orthant.
An unbounded one-dimensional face must therefore be
$h^0+q\one_e$, $q\geq0$.  Such a face is a closed half-line, and its
endpoint $h^0$ is a vertex of the face and hence of $P$.

Suppose first that $h^0_e=0$.  At $q>0$ the degree rows at the two endpoints
of $e$ are loose.  On the old support let $R$ be the incidence matrix of the
remaining tight rows.  The new column is zero on those rows, so the face
has dimension $|\operatorname{supp}h^0|+1-\rank R$.  It is one-dimensional
exactly when the old support columns remain independent.  In a unit star,
its centre is already loose, whereas deleting a leaf row loses the sole row
fixing that edge.  In a $K_2$, its two tight rows are duplicates, and deleting
one retains rank; deleting a triangle row loses rank.  Thus both endpoints
of a new edge must be loose star centres or $K_2$ endpoints. The two endpoints
of the same $K_2$ already form an edge in the support.

On six vertices this gives exactly three cases:
\begin{equation}\label{hc6:390}
 90\cdot1+60\cdot2+15\cdot12=90+120+180=390.
\end{equation}
They are, respectively, the centre-centre join of two $K_{1,2}$, a centre
joined to either endpoint in $K_{1,3}\sqcup K_2$, and an edge between two
different matching edges.  The other three cover types have fewer than two
eligible endpoints.  Each old positive weight here is $1$.  A proper section
$h(S)=1$ at $q>0$ must mark $e$ and no other positive edge, giving $q=1$.
Zero-coordinate markings do not create new points.  Distinct minimal faces
have disjoint relative interiors, so these are $390$ distinct section vertices.

For completeness, increasing an existing unit edge deletes its tight leaf
row, or both duplicate rows of a $K_2$, and lowers the old rank by exactly
one.  It therefore opens a one-dimensional face; there are
$6\cdot5+60\cdot4+90\cdot4+15\cdot3+60\cdot2=795$ of them.  Marking that
edge makes the sum exceed $1$, while leaving it unmarked makes the marking
sum constant, so none gives a proper interior section.  Increasing a half
triangle edge removes two independent degree rows and opens a
two-dimensional face.  Thus the unbounded faces number $795+390=1185$, and
only the $390$ in \eqref{hc6:390} contribute new marked-section vertices.

\subsection{Bounded sections by their endpoints}
\label{hc6:bounded-count}

On a bounded base edge $[h^0,h^1]$, a marking $S$ cuts properly exactly when
$h^0(S)$ and $h^1(S)$ strictly straddle $1$. The marked sum is affine, so this
test also fixes the intersection point uniquely. Its base point identifies
the minimal face of $P$, and $x$ recovers $S$ in that face's positive support.
Thus even markings with the same base point count separately.

\paragraph{All degrees tight.}
The face $F=\{h\in P:\deg_h(v)=1\text{ for all }v\}$ is bounded because
$2\sum_e h_e=6$. By Lemma~\ref{hc6:base-covers} its vertices are the $15$ unit
perfect matchings and the $10$ pairs of half-weight triangles. For a pair of
vertices, the smallest face containing them has dimension equal to the
nullity of the incidence equations on their support union. Their midpoint
is positive on that union, so it imposes no further active inequalities.
In particular a union of at least eight edges cannot give adjacency.

Two distinct matchings differ on one alternating cycle, of length four or
six. Its equations leave one free parameter, with any common edge fixed.
There are $15\binom32=45$ pairs with a common edge and $\binom{15}{2}-45=60$
without one. A matching has either one or three edges between the triples of
a triangle partition, by parity. One cross edge gives the two triangles and
bridge in~\eqref{hc6:bounded-example}, with one free parameter. There are
$10\cdot3^2=90$ such pairs. Three cross edges give a nine-edge union. Two
distinct triangle partitions have just two common edges, since their two
parts meet in sizes $2,1,1,2$ up to order. Their union has ten edges. This
exhausts adjacency in $F$. Behrend~\cite[Theorem~25]{Behrend2013}
gives a general adjacency criterion for fractional perfect $b$-matching polytopes.

For matching endpoints the marked sums are integers. The lower sum must
vanish, and the marking consists of at least two edges exclusive to the
higher endpoint. Write $f(k)=2^k-1-k$ for the number of ways to select at
least two of $k$ edges. The four- and six-cycles give $2f(2)=2$ and $2f(3)=8$
markings per support. On the two triangles joined by a bridge, let $i$ count
the marked triangle edges incident to the bridge, $j$ count the other marked
triangle edges, and $r$ indicate whether the bridge is marked. The endpoint
sums are $(i+j)/2$ and $j+r$. If the first is below $1$ and the second above
$1$, then $i=0$ and $j=r=1$. If the second is below $1$ and the first above
$1$, then $j=r=0$ and $i\geq3$. There are $2+4+1=7$ markings. The $195$
all-tight base edges therefore give
\begin{equation}\label{hc6:1200}
 45\cdot2+60\cdot8+90\cdot7=1200.
\end{equation}

\paragraph{At least one slack degree.}
At an interior point of a base edge, let $H$ be the positive support and
$L$ the set of vertices with degree greater than $1$. The minimal face fixes
coordinates outside $H$ at zero and degrees outside $L$ at one. Its dimension
is the nullity of those incidence equations and adds over components. Its
recession directions are precisely the nonnegative vectors supported on
edges of $H$ joining vertices of $L$. Thus in the bounded case no two such
vertices are adjacent in $H$.

Exactly one component varies on the edge. In an all-tight component a leaf
forces an isolated unit edge. A component on three vertices without a leaf
is a fixed half triangle. A varying all-tight component therefore needs at
least four vertices. A separate slack component needs at least three, since
a single slack edge is unbounded. So the varying component contains a slack
vertex. In a connected
component with $v$ vertices and $\ell>0$ slack rows the tight incidence rows
have rank $v-\ell$. Indeed, extend a row dependence by zero on the slack
vertices. Along each edge the two coefficients sum to zero, so connectivity
forces every coefficient to vanish. A varying component therefore has
$v-\ell+1$ edges. Connectivity gives either a tree with two slack vertices
or a one-cycle graph with one slack vertex.

Every leaf of the varying component is tight, since otherwise its incident
weight exceeds one and its neighbour is also slack, contradicting
boundedness. A bounded component on two vertices has a fixed unit edge.
Thus the neighbour of a leaf in the varying component has a further edge.
The leaf edge has weight one, so that neighbour is slack. Any vertices
outside the varying component must be covered by fixed components, each on
at least two vertices. These facts constrain the support as follows.

\begin{itemize}
\item In a tree, take the path between the two slack vertices. Every branch
off this path is a single leaf at an end. A branch with more than one edge
would have a farthest leaf whose neighbor lies off the path, but every leaf
has a slack neighbor. The path has length at least two
and its weights alternate $t,1-t$. Each end needs an attached leaf, since
otherwise it is itself a leaf and hence tight. With these attachments
the full interval $0\leq t\leq1$ is feasible.
At least five vertices are used, so all six must be used to avoid an
uncovered vertex. The path has length two with leaves split $1,2$, or length
three with leaves split $1,1$.
\item If the slack vertex is on the cycle, all attachments are leaves at
that vertex. Cycle weights alternate $t,1-t$ starting there. For an even
cycle its two incident weights sum to one, requiring a leaf. For an odd
cycle both incident weights are $t$. With leaves, $0\leq t\leq1$, while
without leaves the slack inequality gives $1/2\leq t\leq1$. There is a
triangle with $0$, $1$, or $3$ leaves, a four-cycle with two leaves, or a
five-cycle with one leaf. The leafless triangle has a fixed cover on the
other three vertices. The one-leaf triangle has a fixed edge.
\item If the slack vertex is off the cycle, a path joins it to the cycle.
Every other attachment is a leaf at the slack vertex. An even cycle is
impossible because the alternating sum of its degree equations forces the
attachment edge to have weight zero. If $q$ is the first path weight, the
cycle weights alternate between $(1-q)/2$ and $(1+q)/2$ starting at the
attachment. Path weights alternate $q,1-q$, so the slack vertex needs a
leaf. The six vertices force a triangle with either one path edge and two
leaves or two path edges and one leaf. In both cases $0\leq q\leq1$.
\end{itemize}

In each listed shape these equations give a full segment with the prescribed
positive support and slack rows in its interior. Fixed components have
unique weights by Lemma~\ref{hc6:base-covers}. Thus each listed support and
slack set specifies exactly one base edge.

A fixed unit edge cannot be marked in a proper cut. For the tree and the
cycles with leaves at the slack vertex, the remaining weights form two
alternating groups with endpoint weights $0,1$ and $1,0$. If their sizes
are $a,b$, the count is $f(a)+f(b)$ by the same integer endpoint test.
For the leafless triangle the endpoint sums are $c+(i+j)/2$ and $c+i$,
where $i$ counts selected cycle edges at the slack vertex, $j$ indicates the
opposite edge, and $c$ is the fixed marked weight. A crossing requires
$c=0$ or $1/2$. If the first sum is below one, $i+j+2c\leq1$ implies the
second is at most one. If the second sum is below one, $i=0$ implies the
first is at most one. There are no proper cuts.

For the cases with a path off the triangle, let $i$ count the selected
triangle edges incident to the attachment and let $j,r,s$ indicate selection
of the opposite edge and the first and second path edges, respectively.
Set $s=0$ when the second path edge is absent. The endpoint sums at $q=0,1$
are $(i+j)/2+s$ and $j+r$. A crossing with the first sum below one requires
$j=r=1$ and $i=s=0$, giving one marking. A crossing in the other direction
requires $j=r=0$, $s=1$ and $i\geq1$, giving three extra markings when the
second path edge exists.

\begin{table}[ht]
\centering
\small
\begin{tabular}{lrrr}
\toprule
Varying support and slack rows & Labeled edges & Marks per edge & Sections\\
\midrule
Tree, path length $2$ and leaf split $1,2$ & $360$ & $0$ & $0$\\
Tree, path length $3$ and leaf split $1,1$ & $360$ & $1$ & $360$\\
Triangle with no leaves & $240$ & $0$ & $0$\\
Triangle with one leaf & $180$ & $1$ & $180$\\
Triangle with three leaves & $60$ & $1$ & $60$\\
Four-cycle with two leaves & $180$ & $2$ & $360$\\
Five-cycle with one leaf & $360$ & $5$ & $1800$\\
Triangle with off-cycle slack, path length $1$ & $180$ & $1$ & $180$\\
Triangle with off-cycle slack, path length $2$ & $360$ & $4$ & $1440$\\
\midrule
Total & $2280$ & & $4380$\\
\bottomrule
\end{tabular}
\caption{Bounded base edges with slack and their proper marked sections.
The leafless triangle row combines $180$ edges with a fixed $K_{1,2}$ and
$60$ with a fixed half triangle.}
\label{hc6:bounded-shapes}
\end{table}

For the first tree choose the internal path vertex, the two slack ends in
order of increasing leaf count, and the single leaf at the first end. This
gives $6\cdot5\cdot4\cdot3=360$. The other tree is a six-vertex path with
$6!/2=360$ labelings. For an on-cycle slack row, a rooted triangle has
$\binom63\cdot3=60$ labelings. The leafless row has four choices of fixed
cover on the remaining triple, the one-leaf row has three choices of leaf,
and the three-leaf row has no further choice. The rooted four- and five-cycle
counts are $\binom64\cdot3\cdot4=180$ and $\binom65\cdot12\cdot5=360$.
For off-cycle slack, first root the triangle at its attachment. There are
three choices of slack vertex for a one-edge path, with the other vertices
as leaves, and six orders of the remaining vertices for a two-edge path.
This gives the labeled edges and the $4380$ marked sections in
Table~\ref{hc6:bounded-shapes}.

\subsection{The facet and orbit counts}

\begin{proposition}[Six-vertex facet and orbit counts]\label{hc6:census}
The cone $\HC(V)$ on six vertices has $7471$ facets in $33$ orbits under
vertex permutations.
\end{proposition}

The two totals have a separate Lean proof. The hand argument below also
gives the decomposition in Table~\ref{hc6:count-summary}.

\begin{proof}
The cone and marking reductions give the facet counts from the preceding
cases. For the orbits, the coordinate map commutes with permutations, and
normalizing by $\sum_e x_e$ commutes with them as well. By the support
descriptions, any two base covers of the same type, or base edges of the
same contributing shape, are related by a vertex permutation. A marked
base point determines its base face. On a fixed edge, the equivalences of
markings are exactly those induced by the automorphisms of its support
graph preserving the tight set. These automorphisms may exchange the
endpoints of a bounded edge. At a base vertex the corresponding
equivalences come from the symmetries of its weighted cover.

The exceptional axis and pure-$u$ rays give two orbits. The six cover
types in Table~\ref{hc6:base-table} have respectively $1,2,1,1,2,2$
nonpartial orbits. In the second type the two options distinguish the star
and the isolated edge. In the fifth type they distinguish one unit edge
and two half edges. In the sixth type the marked half edges are either in
the same triangle or in different triangles. Triangle and star symmetries
give a single partial orbit. Each of the three unbounded joins has one
orbit by the symmetries of its cover.

The all-tight supports give $1,2,3$ orbits. The four-cycle symmetries
exchange its two alternating groups. On the six-cycle, rotations and
reflections are transitive on the markings of a fixed size, either two or
three. On the two triangles the three types distinguish the bridge with
one opposite edge, three incident edges, and all four incident edges.
Swapping the triangles and their nonbridge vertices gives transitivity
within each type.

Five contributing slack shapes give one orbit each. These are the
length-three tree, the triangles with one and three leaves, the four-cycle,
and the one-edge path off a triangle. The four-cycle reflection fixing
the slack vertex exchanges its two alternating groups. On the five-cycle
the rooted reflection swaps the two incident edges and fixes the third
edge of their alternating group. Thus two-element selections from that
group split into two orbits. Selecting all three or selecting both edges
of the other group gives two more. On the triangle with a two-edge path,
one orbit marks the opposite triangle edge and the first path edge. The
other two orbits mark the second path edge and either one or both incident
triangle edges, with reflection exchanging the two singleton choices.
Thus the slack sections give $5+4+3=12$ orbits.
\end{proof}

\begin{table}[ht]
\centering
\begin{tabular}{lrr}
\toprule
Source of the facet & Facets & Orbits\\
\midrule
$z$-axis & $1$ & $1$\\
Pure-$u$ rays & $15$ & $1$\\
Base vertex, no partial edge & $1125$ & $9$\\
Base vertex, one partial edge & $360$ & $1$\\
Unbounded edge section & $390$ & $3$\\
Bounded edge section, all degrees tight & $1200$ & $6$\\
Bounded edge section, at least one slack degree & $4380$ & $12$\\
\midrule
Total & $7471$ & $33$\\
\bottomrule
\end{tabular}
\caption{The six-vertex facet and orbit counts by marked-cover class.}
\label{hc6:count-summary}
\end{table}

\subsection{Exact census cross-check}\label{hc6:crosscheck}

The Version~2 programs enumerate the dual rays from the balance equations.
They start with the $36$ coordinate rays and impose the
six balance equations~\eqref{hc6:balance} one at a time. At each step,
the algorithm keeps the rays on the new hyperplane and intersects it
with the two-dimensional faces whose two rays have opposite signs.
These are all the possibilities, since a proper hyperplane cut through
the relative interior of an old face lowers its dimension by one.
The earlier support gives the exact algorithm and its completeness
argument.

One implementation identifies the two-dimensional faces by containment
of old ray supports. The other reverses row and column orders and
computes ranks modulo $101$. Every balance matrix column has Euclidean
norm at most $2$, so its minors have absolute value at most $2^6=64$.
The modular ranks therefore equal the rational ranks. Both implementations
agree on the full intermediate vector sets after relabeling, with counts
$75,178,462,1376,4251,7470$. Adding the $z$ ray gives exact agreement
with the $7\,471$-row cut-coordinate table supplied in the original
target-search packet. Permutation closure gives $33$ orbits.

The census totals were already known during development of the hand
proof. Internal checks during that work compared the hand construction
on the two bounded slices with the corresponding exact census vectors. The
all-tight and slack comparisons agreed on all $1\,200$ and $4\,380$
vectors, respectively, and on their $6$ and $12$ orbits. The companion
report specifies the scope of these checks. The hand proof uses only
the dual reduction, the geometry of $P$ and $Q$, and the counts of
supports and markings.

\section{Scope, further extensions, and assurance}\label{sec:assurance}
\subsection{Scope and further directions}
The principal theorem concerns five nonempty blocks of a fixed visible
vertex set and arbitrary nonnegative real capacities. It classifies this
family of facets only. The marked-cover construction is a six-vertex dual
description limited to that vertex set. A further question is whether
similar descriptions exist for other facet families. Hidden-vertex
minimum-cut realization, approximate representation and reconstruction
algorithms are outside the statements of this paper.

\subsection{Research standard, status and verification}
The AI Assisted Mathematical Research Public Release Standard (AIM-R),
version~2.6, editorial edition~2~\cite{AIMR26}, is the author's own published
research and verification protocol. The Version~5 claim coverage record,
\nolinkurl{reports/V5_CLAIM_COVERAGE.md}, maps the claims to their evidence.

Theorem~\ref{thm:fiveblock} is established by the mechanical proof route.
Lean checks the literal eight-term functional on the cone of symmetric
normalized cut functions. For every finite vertex type and every surjective
five-label map, the functional is valid and its zero face is a geometric
facet precisely when the helper fiber is a singleton. Lean also checks that
equality of those faces recovers the helper vertex, the marked block and
the three unordered auxiliary blocks. The resulting bijection counts
distinct geometric facets of the specified family as
$4n\stirling{n-1}{4}$ for $n\geq5$. The formal family is empty for $n<5$.
Lean proves the theorem through a kernel-span formulation of duplication,
an explicit fourteen-cut reconstruction for the five-vertex base, and a
kernel-vector argument for a split helper. The Verification and
Reproducibility Report maps these steps to the written proof. The general
even-hyperedge basis, numerical ambient dimension, and the 55-condition
description on five vertices have separate support.

The two totals in Proposition~\ref{hc6:census} are established by a separate
mechanical proof. Lean checks that the geometric facets of $\HC(V)$ for
$V=\{0,\ldots,5\}$ correspond to the minimal supports of the cone $K$
in~\eqref{hc6:product}, together with one axis. A minimal support
is an inclusion-minimal set of positive coordinates of a nonzero vector.
After each balance row the certificate checks that every nonzero feasible
vector contains a listed support. The final list is an antichain and
contains exactly $7\,470$ minimal supports. The support archive explains
the containment witnesses and pruning in
\nolinkurl{lean/hc6/SUPPORT_CERTIFICATE.md}.
The orbit proof checks the coordinate action of all $720$ vertex
permutations. Each listed support has a permutation witness relating it
to a representative, and each of the $32$ representatives is canonical
in its orbit. The geometric correspondence carries the literal vertex
relabeling action to the support action. The fixed axis contributes one
more facet and one more orbit. Thus Lean checks $7\,471$ actual facets and
$33$ orbits of those facets.
Both Lean statements use \texttt{Fin 6} as their vertex type. For an
arbitrary six-element vertex set, the written argument transports the
cut generators along a bijection and conjugates the relabeling action.

The marked-cover classification and the individual rows of
Tables~\ref{hc6:base-table}--\ref{hc6:count-summary} retain provisional
status. The written proof supplies those classes and a hand derivation
of both totals. Two exact integer double-description implementations use
different orders and adjacency tests and produce the same full stage sets
and final normals. They reproduce $7\,471$ facets in $33$ permutation
orbits. The accompanying report distinguishes the mechanical results, the
written classification, the census and the separate adversarial AI checks.

\subsection{AI assistance and actual human assessment}
Robert Barritz selected the scope and commissioned the investigation and
checks, and retains responsibility for release and corrections.
Codex (OpenAI) assisted with derivation, proof development, Lean formalization,
exact computation, literature comparison and exposition, including the
six-vertex hand derivation and the subsequent formal proofs of its totals. ChatGPT (OpenAI) provided adversarial
AI review of earlier five-block and marked-cover arguments and finite
six-vertex support, including the refinement into bounded and unbounded
sections. Claude (Anthropic) reviewed an earlier private manuscript and
examined the correspondence between Theorem~\ref{thm:fiveblock} and Lean
in the reviewed Version~2 draft, with separate six-vertex checks.
Claude also performed a focused adversarial review of the six-vertex hand
proof in Revision~V3-R1, including computational checks of the class and
orbit counts. In Revision~V4-R1, Claude examined the correspondence of
the six-vertex Lean statements with the paper, including the action on
facets, and reviewed selected sources and the replay design. Separate
\texttt{cddlib} computations agreed with both totals. That review used
source inspection and did not run Lean. ChatGPT (OpenAI) reviewed the
attribution update and affected exposition in the preceding Version~5
candidate. The accompanying report identifies the exact reviewed editions
and the scope of each check. No qualified human mathematical examination
is recorded.

\subsection{Tools and computational resources}
\noindent\textbf{Tool and Computational Resource Disclosure.}
The supporting implementation uses Python's standard library with integer
and rational arithmetic. Two double-description implementations use different
row and column orders and different adjacency predicates. Both generate
vectors from the balance equations and compare them with the supplied
facet list. The report gives the malformed-input controls, exact
inputs and resource receipts. Earlier review checks used NumPy. The
reproduction route uses only the Python standard library.

The Version~2 Windows replay of the all-$n$ proof restored pinned
dependencies from an empty cache and rebuilt 56 project modules with Lean~4.35.0 and \texttt{-t0}. It checked
254 axiom lists against Lean's standard axioms and rejected 18 false
statements. It trusts the compiled dependencies and installed Lean
distribution, including its kernel libraries and standard library.
The verifier hashes the launcher and selected cache files and checks the
reported version and commit. The archive records selected replay results,
the count transcript and hashes of the retained receipts.

The six-vertex project was rebuilt from an empty project object directory
using the same Lean version and \texttt{-t0}. The build regenerated the 12
import headers and compiled all 527 source modules in dependency order,
using the pinned compiled external libraries and Version~2 project
objects. All 620 cached six-vertex project files matched the rebuild
byte for byte. The exact finite certificate tests were evaluated in the
kernel. The final facet and orbit declarations each report only
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
Lean~4.35.0 exports transitive axiom summaries for public declarations,
including dependencies through private proof bodies. The endpoint audit
uses those summaries for imports. A separate cached replay checks the
two endpoint sources and the rejection controls against the pinned
compiled objects and Lean installation.

\subsection{Reproducibility and supporting material}
The Zenodo version family is \url{https://doi.org/10.5281/zenodo.23993852}.
The preceding Version~4 is available at
\url{https://doi.org/10.5281/zenodo.24088034}.
Version~3 is available at \url{https://doi.org/10.5281/zenodo.24044586}.
Its companion ZIP is included byte for byte in the current support archive.
It preserves the hand count cross-checks and the nested Version~2 support,
including the Windows replay instructions for the all-$n$ Lean proof.

The \texttt{lean/hc6/} directory of the current support archive gives the
six-vertex Lean sources, the clean-build record, the axiom results and
the cached replay route. Its instructions identify the toolchain, base
dependency cache and checked project objects used by the two endpoints. The archive also contains
the article sources and the Verification and Reproducibility Report at
\texttt{reports/}\allowbreak\texttt{HCC\_PREPRINT\_V5\_VERIFICATION\_REPORT\_20261112.txt}.
The report records this revision's source comparison and exact artifact
identity. It points to the Version~4 verification record for the checked
mathematical scope, review history and earlier literature search.
The Public Research Assurance Record is at
\nolinkurl{reports/HCC_PREPRINT_V5_RESEARCH_ASSURANCE_RECORD_20261112.txt}.

\subsection{Reuse and declarations}
Original text and original supporting code are offered under CC0~1.0
Universal. Cited and third-party material retains its applicable rights.

\subsection{Corrections}
Reports may be submitted at \mbox{\url{https://tally.so/r/XxVr7O}}.
Please identify the edition and affected statement. Released editions will be
preserved and substantive corrections linked to the versions they affect.
The protocol in~\cite{AIMR26} governs the response process.

\paragraph{Acknowledgment.}
I thank Professor Yutaro Yamaguchi for providing the published versions
of his 2016 article and Grishuhin's 1989 article.

\end{document}